\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \newcommand{\scriptmap}[1]{%
    \pdfglyphtounicode{tfm:lmsy#1/E}{2130}%
    \pdfglyphtounicode{tfm:lmsy#1/V}{1D4B1}%
    \pdfglyphtounicode{tfm:lmsy#1/R}{211B}%
    \pdfglyphtounicode{tfm:lmsy#1/L}{2112}%
  }
  \scriptmap{10}\scriptmap{9}\scriptmap{8}\scriptmap{7}\scriptmap{6}\scriptmap{5}
\fi
\usepackage[top=26mm,bottom=25mm,left=28mm,right=28mm,
            headheight=15pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage{array,tabularx,tikz}
\definecolor{ochre}{HTML}{924714}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\definecolor{ink}{HTML}{172F47}
\definecolor{sea}{HTML}{00635E}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
            bookmarksnumbered=true,pdfdisplaydoctitle=true,
            pdfauthor={Qi-Yang Zheng},
            pdftitle={Divisor counts and distinct prime factors on consecutive integers and linear forms}]{hyperref}
\ifdefined\PrintEdition
  \colorlet{ink}{black}
  \colorlet{sea}{black}
  \colorlet{ochre}{black}
  \hypersetup{hidelinks}
\else
  \newcommand{\pagecount}{\small\thepage\,/\,\pageref*{lastpage}}
  \fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\pagecount}%
    }
\fi

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qp}{\mathbb Q_{>0}}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\KL}{K_{\LL}}
\newcommand{\CL}{C_{\LL}}
\newcommand{\GL}{\Gamma_{\LL}}
\newcommand{\DL}{\delta_{\LL}}
\newcommand{\djL}{d_j^{\LL}}
\newcommand{\RB}{\mathcal R}
\newcommand{\lead}[1]{\par\addvspace{6pt}\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\radix}{B_{\mathrm{base}}}
\newcommand{\reserved}{B_e^{\mathrm{res}}}
\newcommand{\ztot}{z_v^{\mathrm{tot}}}
\newcommand{\Hmax}{H_{\max}}
\newcommand{\go}[1]{\hyperref[sec:#1]{\S\ref*{sec:#1}}}
\newcommand{\tabletitle}[2]{%
  \par\noindent\refstepcounter{table}\label{#1}%
  {\small\bfseries\color{ink}Table \thetable.\enspace #2}\par\nobreak}
\newcommand{\tablehead}{%
  \toprule
  \textit{Symbols} & \textit{Meaning} & \textit{Used in}\\
  \midrule}
\newcommand{\subhead}[2]{\subsection*{#1}\label{#2}%
\addcontentsline{toc}{subsection}{#1}}

\title{Divisor counts and distinct prime factors\\[5pt]
on consecutive integers and linear forms}
\author{Qi-Yang Zheng}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
    {\LARGE\bfseries\color{ink}\@title\par}
    \vspace{6pt}
    {\large\@author\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
For each $r\ge2$ we construct positive integers $K_r,C_r$ such that
for any $\mathbf u\in\mathbb N^r$ and $\mathbf t\in\mathbb Z_{\ge0}^r$,
infinitely many $n$ satisfy $\tau(n+j)=K_r2^{t_j}u_j$ and
$\omega(n+j)=C_r+t_j$ for $0\le j<r$. Taking $\mathbf t=\mathbf0$
gives a common value of $\omega$ for every choice of $\mathbf u$.
We can also prescribe the successive ratios of the two counts independently.
Both results extend to integral linear forms of positive slope with distinct roots.
\end{abstract}

\section{Consecutive integers}\label{sec:intro}
Write $\tau(n)$ for the number of positive divisors of $n$ and $\omega(n)$
for the number of distinct prime divisors. Erd\H{o}s and Mirsky
\cite[p.~259]{em} asked how long a run of equal divisor counts can occur
below a given bound. Heath-Brown \cite{pair} proved that
$\tau(n)=\tau(n+1)$ infinitely often. Goldston, Graham, Pintz and
Y{\i}ld{\i}r{\i}m \cite{ggpy} obtained infinitely many such pairs with
$\tau=24$ and $\omega=4$ at both positions.

Throughout, $\N=\{1,2,\ldots\}$ and $I=\{0,\ldots,r-1\}$.

\begin{theorem}[Consecutive values]\label{thm:consec}
For each integer $r\ge2$ there are explicit positive integers $K_r,C_r,k_r$
with the following property. Given $\mathbf u\in\N^r$ and
$\mathbf t\in\Z_{\ge0}^r$, put
\[
             V_j(n)=\frac{\tau(n+j)}{2^{t_j}u_j}\qquad(j\in I).
\]
As $X\to\infty$, the number of positive integers $n\le X$ satisfying
\begin{equation}\label{eq:main}
 \begin{gathered}
 V_0(n)=V_1(n)=\cdots=V_{r-1}(n)=K_r,\\[2pt]
 \omega(n)-t_0=\omega(n+1)-t_1=\cdots=\omega(n+r-1)-t_{r-1}=C_r
 \end{gathered}
\end{equation}
is $\gg_{r,\mathbf u,\mathbf t}X/(\log X)^{k_r}$.
\end{theorem}

The \hyperref[alg:constants]{algorithm on p.~\pageref*{alg:constants}} computes
$K_r,C_r,k_r$ from $r$ alone. The implied constant and the threshold for $X$
may also depend on $\mathbf u,\mathbf t$.

\begin{corollary}[Equal divisor counts]\label{cor:runs}
For every integer $r\ge2$ there are positive integers $K_r$ and $C_r$ such that
\[
 \begin{aligned}
  \tau(n)&=\tau(n+1)=\cdots=\tau(n+r-1)=K_r,\\[3pt]
  \omega(n)&=\omega(n+1)=\cdots=\omega(n+r-1)=C_r
 \end{aligned}
\]
hold simultaneously for infinitely many $n\in\N$.
\end{corollary}
\begin{proof}
Take $u_j=1$ and $t_j=0$ for every $j$ in \eqref{eq:main}.
\end{proof}

Corollary~\ref{cor:runs} extends Heath-Brown's theorem \cite{pair} on equal
divisor counts from adjacent pairs to runs of any fixed length. For each
$r$, the same pair of values $(K_r,C_r)$ of $\tau$ and $\omega$ occurs
on infinitely many such runs.
Section~\ref{sec:end} (p.~\pageref{sec:end}) gives $K_3$ and $C_3$ explicitly.

\newpage
\lead{Exact run lengths}
At length $r+2$, take $\mathbf u=(2,1,\ldots,1,2)$ and $\mathbf t=\mathbf0$.
The two neighbours have twice the common divisor count, so the run has
length exactly $r$. D\"untsch and Eggleton \cite[Theorem~9.2]{de} proved
unboundedness under Schinzel's hypothesis~H. See also
\cite[\S5, item~7]{dl} and \cite[pp.~1--2]{lv}.

\lead{Prescribing ratios}
Eberhard \cite{eb} proved that $\tau(n+1)/\tau(n)$ takes every positive
rational value infinitely often. Nguyen Xuan Tho \cite[Theorem~1.3]{tho}
treats any fixed gap. For a block we want all ratios at the same $n$.
For example, $(14,21,15)$ gives the ratios $3/2$ and $5/7$.
Theorem~\ref{thm:consec} realizes $K_3(14,21,15)$ with $\omega$ constant.

\begin{corollary}[Simultaneous ratios]\label{cor:ratios}
For any two lists $x_1,\ldots,x_{r-1}$ and $y_1,\ldots,y_{r-1}$ in
$\Qp$, infinitely many $n\ge2$ satisfy
\[
 \frac{\tau(n+j)}{\tau(n+j-1)}=x_j,\qquad
 \frac{\omega(n+j)}{\omega(n+j-1)}=y_j
 \qquad(1\le j<r).
\]
The count up to $X$ is $\gg_{r,\mathbf x,\mathbf y}X/(\log X)^{k_r}$.
\end{corollary}
\begin{proof}
Put $\alpha_0=\theta_0=1$, $\alpha_j=\prod_{i=1}^j x_i$ and
$\theta_j=\prod_{i=1}^j y_i$. Choose a common denominator $D_y\in\N$
of the $\theta_j$ large enough that $t_j=D_y\theta_j-C_r\ge0$ for all $j$.
Take $D_x\in\N$ to be the least positive common denominator of the
rationals $\alpha_j/2^{t_j}$. Then $u_j=D_x\alpha_j/2^{t_j}\in\N$, so
\eqref{eq:main} gives
\[
           \tau(n+j)=K_rD_x\alpha_j,\qquad \omega(n+j)=D_y\theta_j.
\]
Taking successive ratios proves the claim with the same counting exponent.
\end{proof}

\lead{Linear forms}
Let $\LL=(L_j)_{j\in I}$, where $L_j(n)=a_jn+b_j$ with
$a_j\in\N$ and $b_j\in\Z$. The content of $L_j$ is $g_j=\gcd(a_j,b_j)$.
A form is primitive if its content is one.

\begin{theorem}[Linear forms]\label{thm:forms}
If the roots $-b_j/a_j$ are distinct, Theorem~\ref{thm:consec} holds
with $L_j(n)$ in place of $n+j$ and $\KL,\CL$ in place of $K_r,C_r$.
These constants depend only on $r$ and the contents $g_j$. The exponent
$k_r$ is unchanged. The implied constant and threshold may also depend on
$\LL$. We count only $n$ with every $L_j(n)>0$.
\end{theorem}

\lead{Example}
The forms $\LL=(n,2n+1,3n+1)$ have distinct roots $0,-1/2,-1/3$.
Taking $\mathbf u=(4,2,1)$ and $\mathbf t=(0,1,2)$ in Theorem~\ref{thm:forms}
gives infinitely many $n$ satisfying
\[
 \begin{aligned}
  \tau(n)&=\tau(2n+1)=\tau(3n+1)=4\KL,\\[3pt]
  \omega(n)&=\omega(2n+1)-1=\omega(3n+1)-2=\CL .
 \end{aligned}
\]

The divisor counts agree, while the number of distinct prime factors
increases by one at each step.

\par\medskip
\noindent\textbf{\color{ink}Results at a glance}\par\nobreak
{\small
\renewcommand{\arraystretch}{1.18}%
\noindent\begin{tabularx}{\linewidth}{@{}lL@{}}
\toprule
\hyperref[thm:consec]{Theorem~\ref*{thm:consec}} & Joint values of $\tau$ and $\omega$ on consecutive integers.\\
\hyperref[cor:runs]{Corollary~\ref*{cor:runs}} & Runs of any fixed length on which both counts are constant.\\
\hyperref[cor:ratios]{Corollary~\ref*{cor:ratios}} & Two independent lists of successive ratios, realized together.\\
\hyperref[thm:forms]{Theorem~\ref*{thm:forms}} & The same prescriptions for linear forms with distinct roots.\\
\bottomrule
\end{tabularx}\par}

\noindent The \hyperref[sec:reduction]{proof map} is on p.~\pageref{sec:reduction}.
The two sieves occupy pp.~\pageref{sec:first}--\pageref{alg:constants},
the proof for linear forms is on p.~\pageref{sec:linear}, and the constants
for triples are on p.~\pageref{sec:end}.

\newpage
\section{How the two counts fit together}\label{sec:reduction}

We apply Heath-Brown's almost-prime theorem twice. The first sieve
fixes the dilations $D_e$ of the candidate copies. Each $D_e$ has at
most $W$ prime factors beyond those we reserve in advance. We can
compensate for their number $z_e$ as soon as we know it. The second
sieve supplies many translations. Each brings new prime counts
$c(v)\le R$, so we prepare labels that work for every possible outcome.

\subsection*{Separating the two counts}
A sieve can give a squarefree factor $F$ with a bounded yet unknown number
of prime divisors. If $(F,a)=1$ and $c=\omega(F)$, then
\[
        \tau(aF)=2^c\tau(a),\qquad \omega(aF)=\omega(a)+c.
\]
The same unknown $c$ occurs twice. We separate it from the rest of the
calculation by using the multiplicative function
\begin{equation}\label{eq:rho}
        \rho(a)=\frac{\tau(a)}{2^{\omega(a)}}=
                   \prod_{p^e\Vert a}\frac{e+1}{2}.
\end{equation}
Thus $\rho(aF)=\rho(a)$. We can first arrange the desired value of
$\rho$, then use the choice among many overlapping copies of the shifts
to correct $\omega$. The factor $2^{t_j}$ in \eqref{eq:main} is precisely
what keeps $\rho(n+j)$ independent of $t_j$. Indeed, the targets amount to
\[
       \rho(n+j)=2^{-C_r}K_ru_j,\qquad \omega(n+j)=C_r+t_j .
\]
If we asked only for divisor counts, we could absorb $2^{t_j}$ into $u_j$.
For the joint prescription the inequality $\tau(a)\ge 2^{\omega(a)}$
precludes keeping $\tau(n+j)$ fixed while increasing $t_j$ arbitrarily.

\subsection*{Proof map}
For general shifts $s_j$, a word $e$ indexes one candidate copy.
A vertex $v$ is a position that several copies can share. The copy for
$e$ uses the vertex $v(e,j)$ at position $j$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.29\linewidth}L@{}}
\toprule
Step & Construction & What it achieves\\
\midrule
1\quad\go{reduction} & Normalize by $2^\omega$ &
A squarefree coprime factor leaves $\rho$ unchanged.\\[4pt]
2\quad\go{cover} & Choose labels $h_{e,j}$ &
For every later assignment of counts $c(v)$, some word satisfies
$h_{e,j}+c(v(e,j))=R$ throughout.\\[4pt]
3\quad\go{copies} & Place overlapping copies &
The identity $x_{v(e,j)}=a_e+s_jD_e$ recovers the shifts after translation
and division by $D_e$.\\[4pt]
4\quad\go{first}--\go{local} & Sieve the dilations $D_e$ &
Fix $y$. The $z_e$ extra active primes make the loss in $\omega$
equal to $J-h_{e,j}$, independently of $z_e$.\\[4pt]
5\quad\go{finish} & Sieve the remaining factors &
For many $\xi$, each $c(v)=\omega(F_v(\xi))$ lies in $[1,R]$.
Use the labels from step 2 to select a word.\\
\bottomrule
\end{tabularx}
\end{center}

Step 4 makes the \emph{change} in the counts independent of $z_e$.
The fixed factors still depend on the ordinary primes. In step 5 a
further factor $U_v$ removes that dependence before the second sieve.
Neither $z_e$ nor $c(v)$ enters the \hyperref[alg:constants]{final constants}.

\newpage
\subhead{Notation}{tab:notation}
Tables~\ref{tab:targets}--\ref{tab:sieves} link each group of symbols to its
use in the proof. In particular, $K_r$ multiplies the divisor counts,
while $k_r$ is the exponent of $\log X$.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\setlength{\parskip}{2pt}
\renewcommand{\arraystretch}{1.13}
\medskip
\tabletitle{tab:targets}{Targets, shifts and linear forms}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.223\linewidth}Lr@{}}
\tablehead
$r,\ I$ & Block length and index set $\{0,\ldots,r-1\}$. & \go{intro}\\
$u_j,\ t_j,\ V_j(n)$ & Targets $u_j\ge1$, $t_j\ge0$ and $\tau(n+j)/(2^{t_j}u_j)$. & \go{intro}\\
$K_r,\ C_r,\ k_r$ & Multiplier, offset for $\omega$ and counting exponent. & \go{finish}\\
$\rho(a),\ a^{(M)}$ & $\tau(a)/2^{\omega(a)}$ and the part of $a$ coprime to $M$. & \go{reduction}\\
$s_j,\ M,\ b,\ Y_0$ & Shifts, modulus, residue of $N$ and prime cutoff $Y_0=2E$. & \go{reduction}\\
$Z_j,\ \eta_j$ & $Z_j=(N+s_j)^{(M)}$ and $\eta_j=(N+s_j)/Z_j$. & \go{finish}\\
$K_*,\ C_*$ & Multiplier and offset for the $Z_j$ in Proposition~\ref{prop:core}. & \go{finish}\\
$\gamma_j,\ \Gamma,\ \delta$ & Restored factor, common multiple of the $\tau(\gamma_j)$ and upper bound for the $\omega(\gamma_j)$. & \go{reduction}\\
$\LL,\ L_j,\ g_j$ & Family of forms, $L_j(n)=a_jn+b_j$ and content $\gcd(a_j,b_j)$. & \go{intro}\\
$\Lambda,\ \djL,\ \sigma_j$ & Common slope $\lcm_j a_j$, factor $\Lambda/a_j$ and shift $\djL b_j$. & \go{linear}\\
$\GL,\ \DL$ & Restoration parameters for $\LL$, determined by $r$ and the $g_j$. & \go{linear}\\
$\KL,\ \CL$ & Multiplier and offset in Theorem~\ref{thm:forms}. & \go{linear}\\
\bottomrule
\end{tabularx}\par
\medskip
\tabletitle{tab:words}{Words, vertices and dilations}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.223\linewidth}Lr@{}}
\tablehead
$m,\ \E,\ E$ & Choices per digit, word set $\E$ and word count $E=|\E|=m^r$. & \go{cover}\\
$\V,\ k,\ v(e,j)$ & Vertex set $\V$, size $k=|\V|=rm^{r-1}=k_r$ and layer-$j$ vertex obtained by deleting digit $e_j$ from $e$. & \go{cover}\\
$\RB(d),\ R,\ W$ & Bound for $d$ forms, $R=\RB(k)$ for vertices and $W=\RB(E)$ for words. & \go{cover}\\
$h_{e,j},\ c(v)$ & Label in $\{0,\ldots,R-1\}$ at $(e,j)$ and prime count in $\{1,\ldots,R\}$ at $v$. & \go{cover}\\
$\radix,\ w_e,\ a_e$ & Digit base, increment of $D_e$ and translation of the copy. & \go{copies}\\
$P,\ D_e,\ x_v$ & Common parameter, dilation $P+w_e$ and vertex coordinate $x_{v(e,j)}=a_e+s_jD_e$. & \go{copies}\\
$Y,\ \beta_v$ & Prime cutoff for $D_e$ and the part of $x_v$ independent of $P$. & \go{copies}\\
\bottomrule
\end{tabularx}\par
\medskip
\tabletitle{tab:sieves}{The two sieves and the fixed factors}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.223\linewidth}Lr@{}}
\tablehead
$Q_1,\ y,\ G_e(y)$ & First modulus, variable in $P=P_0+Q_1y$ and factor left after removing the reserved squares. & \go{first}\\
$J,\ \reserved,\ z_e$ & Number $r(R+W)$ of reserved primes per word, product of their squares and ordinary prime count $\omega(G_e(y))$. & \go{first}\\
$\E(v),\ \ztot$ & Words through $v$ and their total $\sum_{e\in\E(v)}z_e$. & \go{local}\\
$H_v,\ \Hmax$ & Number of active primes at $v$ and its bound $m(R-1+W)$. & \go{local}\\
$A_v$ & Part of $T+x_v$ supported on primes dividing the dilations. & \go{local}\\
$U_v,\ f_v,\ p_*$ & Added factor, number of fresh primes and prime with adjustable exponent at the current vertex. & \go{finish}\\
$Q_2,\ \xi,\ F_v(\xi)$ & Second modulus, variable in $T=T_0+Q_2\xi$ and remaining form $(T+x_v)/(\eta_j A_vU_v)$. & \go{finish}\\
\bottomrule
\end{tabularx}\par
\endgroup

\newpage
\subhead{Removing a finite set of primes}{sub:remove}
For $a,M\in\N$, write $a^{(M)}=\prod_{p\nmid M}p^{\nu_p(a)}$ for the
part of $a$ coprime to $M$. Here $\nu_p$ is the $p$-adic valuation
and $\nu_p(0)=\infty$. For example, $60^{(6)}=5$ since $60=2^2\cdot3\cdot5$.

The next proposition lets us prescribe both counts for arbitrary shifts
in a fixed residue class once we remove the primes dividing $M$.

\begin{proposition}[Shifts in a residue class]\label{prop:core}
For each $r\ge2$ there are explicit integers $Y_0\ge r$ and
$K_*,C_*,k_r\ge1$ depending only on $r$.

Let the shifts $s_j$ $(j\in I)$ be distinct integers, $M\in\N$ and
$b\in\Z$. Assume both conditions
\[
 \begin{array}{@{}ll@{\qquad}l@{}}
 \mathrm{(i)} & p\mid M & \text{for every prime }p\le Y_0,\\[4pt]
 \mathrm{(ii)}& \nu_p(b+s_j)<\nu_p(M)
             & \text{for every prime }p\mid M\text{ and every }j\in I .
 \end{array}
\]
Given $\mathbf u\in\N^r$ and $\mathbf t\in\Z_{\ge0}^r$, there are
$\gg X/(\log X)^{k_r}$ positive integers $N\le X$ in the class
$b\bmod M$ with every $N+s_j>0$ such that, for $Z_j=(N+s_j)^{(M)}$,
\begin{equation}\label{eq:core}
 \tau(Z_j)=K_*2^{t_j}u_j,\qquad \omega(Z_j)=C_*+t_j\qquad(j\in I).
\end{equation}
The implied constant and the threshold for $X$ may depend on all fixed data.
\end{proposition}

Condition (ii) includes primes of $M$ above $Y_0$. It ensures that
$\nu_p(N+s_j)=\nu_p(b+s_j)$ for every $p\mid M$ throughout the class
$N\equiv b\pmod M$. We deduce Theorem~\ref{thm:consec} first, then prove
Proposition~\ref{prop:core} in Sections~\ref{sec:cover}--\ref{sec:finish}.

\subhead{Restoring the removed prime factors}{sub:restore}
Suppose that the numbers of interest are $\gamma_jZ_j$, with
$\gamma_j$ supported on primes of $M$. Choose positive integers $\Gamma,\delta$ with
$\tau(\gamma_j)\mid\Gamma$ and $\omega(\gamma_j)\le\delta$ for all $j$. Apply the proposition
with the adjusted targets
\begin{equation}\label{eq:adjust}
 t'_j=t_j+\delta-\omega(\gamma_j),\qquad
 u'_j=\frac{\Gamma}{\tau(\gamma_j)}2^{\omega(\gamma_j)}u_j .
\end{equation}
Since $(\gamma_j,Z_j)=1$, the restored counts satisfy
\begin{equation}\label{eq:restore}
 \begin{aligned}
 \tau(\gamma_j Z_j)&=\tau(\gamma_j)K_*2^{t'_j}u'_j
                    =(\Gamma 2^\delta K_*)\,2^{t_j}u_j,\\
 \omega(\gamma_j Z_j)&=\omega(\gamma_j)+C_*+t'_j=(C_*+\delta)+t_j .
 \end{aligned}
\end{equation}

\begin{proof}[Deduction of Theorem~\ref{thm:consec}]
Take $s_j=j$, $b=1$ and $M=(Y_0!)^2$. Condition (i) holds by construction.
For each prime $p\mid M$, we have $\nu_p(Y_0!)\ge1$. Since $1+j\le r\le Y_0$,
\[
  \nu_p(1+j)\le \nu_p(Y_0!)<2\nu_p(Y_0!)=\nu_p(M).
\]
This proves (ii) and shows that the removed factor of $N+j$ is
$\gamma_j=1+j$. Set $\Gamma=\lcm_{1\le i\le r}\tau(i)$ and
$\delta=r-1$, using $\omega(1+j)\le j$. Equation~\eqref{eq:restore}
gives $K_r=\Gamma 2^\delta K_*$ and $C_r=C_*+\delta$.
\end{proof}

\lead{Example with three shifts}
For $r=3$ the removed factors are $(1,2,3)$ and $\Gamma=\delta=2$.
For equal counts take $\mathbf u=(1,1,1)$ and $\mathbf t=(0,0,0)$.
Equation~\eqref{eq:adjust} gives $\mathbf u'=(2,2,2)$ and
$\mathbf t'=(2,1,1)$. Restoring the factors gives $K_3=8K_*$
and $C_3=C_*+2$ at all three positions.

\newpage
\section{A finite covering}\label{sec:cover}
To prove Proposition~\ref{prop:core} we need more candidate copies
of the shifts than positions. Each position carries one unknown prime
count. Each occurrence of that position gets its own label.

\subsection*{The analytic input}
For an integer $d\ge2$ define
\[
          \RB(d)=\left\lfloor\log_2\!\left(\frac{3d^2+4d+4}{2}\right)\right\rfloor .
\]
We use the following consequence of Heath-Brown \cite[Theorem~1]{hb}.
Let $F_1,\ldots,F_d$ be integral linear forms of positive slope with
distinct rational roots. Assume that for each prime $p$ some residue
avoids all their zeros modulo $p$. Then $\gg U/(\log U)^d$ positive
integers $\ell\le U$ give a squarefree product of positive values with
\[
                   1\le\omega(F_i(\ell))\le \RB(d)\qquad(1\le i\le d).
\]
Indeed, discard finitely many arguments so that each value exceeds one.
Subtracting $2(d-1)$ from the bound $d(3d+8)/2$ on
$\sum_i2^{\omega(F_i(\ell))}$ gives the claim. All forms are fixed as
$U\to\infty$.

\subsection*{Words and vertices}
For an integer $m>2r$ let $\E=\{0,\ldots,m-1\}^r$. Each of the $E=m^r$
words $e=(e_i)_{i\in I}$ selects one vertex in each layer $j$ by
deleting digit $e_j$. Write $v(e,j)=(j\,;\,(e_i)_{i\ne j})$.
For example, $(a,b,c)$ selects $(0\,;b,c)$, $(1\,;a,c)$ and $(2\,;a,b)$.
There are $k=rm^{r-1}$ vertices in the set $\V$. Each belongs to $m$
words, one for each possible value of the deleted digit.

Set $R=\RB(k)$ for the vertices and $W=\RB(E)$ for
the words. Take the first power of two $m>2r$ for which
\begin{equation}\label{eq:mchoice}
                m>rR^r\lceil\log R\rceil .
\end{equation}
Such a power exists since $R=O_r(\log m)$. Here $\log$ is natural.
As the possible counts $c(v)$ range from $1$ to $R$, their complements
$R-c(v)$ range from $0$ to $R-1$. This explains the label set below.

\begin{lemma}\label{lem:labels}
There exist labels $h_{e,j}\in\{0,\ldots,R-1\}$ such that for every
$c:\V\to\{1,\ldots,R\}$ there is a word $e$ satisfying
\begin{equation}\label{eq:cover}
                     h_{e,j}+c(v(e,j))=R\qquad(j\in I).
\end{equation}
\end{lemma}
\begin{proof}
Choose all labels independently and uniformly. For fixed $c$, a word
succeeds with probability $R^{-r}$. Different words use disjoint sets
of random labels even when they share vertices. The probability of
failure for at least one map is at most
\[
 R^k(1-R^{-r})^E\le\exp(k\log R-E/R^r)<1,
\]
since $E/k=m/r$. Thus a single choice of labels works for every map.
\end{proof}

\newpage
\section{Overlapping copies of the shifts}\label{sec:copies}
Fix the labels from Lemma~\ref{lem:labels}. In Proposition~\ref{prop:core}
take $Y_0=2E$ and $k_r=k$. Given the shifts $s_j$, modulus $M$ and
class $b$, we seek distinct integers $x_v$ such that each word gives
a translated and dilated copy of the shifts,
\begin{equation}\label{eq:geometry}
     x_{e,j}:=x_{v(e,j)}=a_e+s_jD_e\qquad (j\in I).
\end{equation}

\subsection*{Two progressions with a shared midpoint}
Take $s_j=j$ for $j=0,1,2$. The words $e=(0,0,0)$ and $e'=(0,1,0)$
differ only in the digit deleted at layer 1. They select the same middle
vertex and different endpoints. The coordinates below come from the
construction that follows.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 vertex/.style={draw,minimum width=3.55cm,minimum height=1.08cm,
 align=center,rounded corners=2pt,inner sep=3pt,font=\small},
 word/.style={vertex,draw=sea,fill=sea!4},
 second/.style={vertex,draw=ochre,fill=ochre!4},
 hd/.style={text=ink,font=\small\bfseries}]
 \node[hd] at (0,1.97) {Layer 0};
 \node[hd] at (5,1.97) {Layer 1};
 \node[hd] at (10,1.97) {Layer 2};
 \node[word] (a) at (0,1) {$(0\,;0,0)$\\[2pt]$x_v=0$};
 \node[word] (b) at (10,1) {$(2\,;0,0)$\\[2pt]$x_v=2P$};
 \node[vertex,draw=ink,fill=ink!5] (c) at (5,0) {$(1\,;0,0)$\\[2pt]$x_v=P$};
 \node[second] (d) at (0,-1) {$(0\,;1,0)$\\[2pt]$x_v=-M\radix$};
 \node[second] (f) at (10,-1) {$(2\,;0,1)$\\[2pt]$x_v=2P+M\radix$};
 \draw[sea,thick] (a.east) -- (c.north west) (c.north east) -- (b.west);
 \draw[ochre,thick,dashed] (d.east) -- (c.south west) (c.south east) -- (f.west);
 \node[font=\small,text=sea] at (5,1.1) {$e=(0,0,0)$};
 \node[font=\small,text=ochre] at (5,-1.1) {$e'=(0,1,0)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\linewidth}
\small\refstepcounter{figure}\label{fig:overlap}
\textbf{Figure \thefigure.} Five of the twelve vertices for $r=3$, $m=2$.
The solid path has common difference $P$ and the dashed path has common
difference $P+M\radix$. The shared middle vertex carries one count
$c(v)$, but the two incidences have separate labels $h_{e,1}$ and $h_{e',1}$.
The diagram is schematic. The choice $m=2$ does not satisfy \eqref{eq:mchoice}.
\end{minipage}
\end{center}

In Figure~\ref{fig:overlap}, both words use the same $c(v)$ at the midpoint.
For a fixed map $c$ their labels are sampled independently. Thus sharing
a vertex preserves the independence used in Lemma~\ref{lem:labels}.

\subsection*{Coordinates for arbitrary shifts}
Choose an integer base $\radix>2m(1+\max_{i,j}|s_i-s_j|)$ and define
\[
 w_e=M\sum_i e_i\radix^i,\qquad a_e=-M\sum_i s_i e_i\radix^i,\qquad
 \beta_{v(e,j)}=M\sum_i(s_j-s_i)e_i\radix^i .
\]
The coefficient of $e_j$ in the last sum is zero, so $\beta_v$ depends
only on the vertex. For an integer $P$ put
\[
  D_e=P+w_e,\qquad x_v=s_jP+\beta_v \qquad(v\text{ in layer }j).
\]
Expanding gives \eqref{eq:geometry}. The $w_e$ are distinct, as are
the $\beta_v$ within any layer. In each comparison, the difference
divided by $M$ has coefficients of absolute value less than $\radix$.
Successive reduction modulo $\radix$ forces every coefficient of a zero
difference to vanish. A sufficiently large $P$ separates the layers since the $s_j$ are distinct.

Once $D_e\mid T+a_e$, we recover the shifts by taking
$N=(T+a_e)/D_e$. Then $N+s_j=(T+x_{e,j})/D_e$ for every $j$.

\newpage
\lead{Isolating the prime divisors of each $D_e$}
Take $Y$ larger than all primes dividing $M$, all $|s_i-s_j|$, all
$|w_e-w_f|$ and all same-layer differences $|\beta_v-\beta_{v'}|$.
Require $P\equiv1\pmod M$. At each prime $p\le Y$ with $p\nmid M$, choose
one class of $P$ that avoids all $-w_e$ modulo $p$. This is possible
since $p>2E$. As a result every prime of every $D_e$ exceeds $Y$.
A common prime of $D_e$ and $D_f$ for $e\ne f$ would divide their
nonzero difference $w_e-w_f$, so the $D_e$ are pairwise coprime.

The choice of $Y$ also separates the other vertices from the word. For $p\mid D_e$ and a vertex
$v\ne v(e,j)$ in layer $j$,
\begin{equation}\label{eq:isolate}
        x_v-x_{e,j}=\beta_v-\beta_{v(e,j)}\not\equiv0\pmod p .
\end{equation}
Thus if $p\mid T+a_e$, the vertices of $e$ are exactly those at which
$p\mid T+x_v$. Comparing vertices in the same layer eliminates the
unknown $P$, so the bound $Y$ was chosen before $P$.

\section{The first sieve and the local factors}\label{sec:first}
Recall $W=\RB(E)$ and put $J=r(R+W)$. We want division by $D_e$ to
remove exactly $J-h_{e,j}$ distinct primes at position $j$, while
multiplying $\rho$ by the same factor at every position. The first sieve
controls the number of primes in $D_e$ that we have not chosen ourselves.

\subsection*{Reserving enough primes}
If $D_e$ contained only reserved primes, $h_{e,j}$ of them would need
to survive division at $j$. Each additional prime lost from $D_e$
requires one more survivor. The first sieve gives $z_e\le W$ additional primes.
Since $h_{e,j}<R$, a reserve of $R+W$ primes for each $(e,j)$ suffices
even though we must choose the reserve before we know $z_e$.

Take these reserves disjoint, using only primes $p>Y$. For each prime
in the reserve of $(e,j)$ impose
\[
                     P\equiv-w_e+p^2\pmod{p^3}.
\]
The $J$ primes of word $e$ therefore satisfy $p^2\Vert D_e$. Let $\reserved$
be the product of their squares. Apply the Chinese remainder theorem
to all the conditions on $P$, including those in Section~\ref{sec:copies}.
Write $P=P_0+Q_1 y$ with $Q_1$ the product of the coprime moduli.
Choose $P_0>0$ large enough to separate the layers for every $y>0$.

Consider the $E$ integral forms
\[
                  G_e(y)=(P_0+Q_1y+w_e)/\reserved .
\]
Their slopes are positive and their roots $-(P_0+w_e)/Q_1$ are distinct.
For $p\mid Q_1$ all forms are units modulo $p$. Indeed, a reserved prime
divides only its own dilation, to order two, and every other prime of
$Q_1$ divides none of the dilations. At $p\nmid Q_1$ at most $E<p$
classes are forbidden. By Section~\ref{sec:cover} we may fix one $y$
for which
\[
 D_e=\reserved G_e(y),\qquad G_e(y)\text{ is squarefree},\qquad
 z_e:=\omega(G_e(y))\le W\qquad(e\in\E).
\]
We call the prime divisors of $G_e(y)$ \emph{ordinary}. Now that $y$
is fixed, mark $h_{e,j}+z_e$ primes in the reserve of $(e,j)$ as
\emph{active at $j$}. Disjointness ensures that each prime is active
at most once.

\newpage
\subsection*{Choosing the translation}
Impose $T\equiv b\pmod M$. At $p^a\Vert D_e$ we have two cases.

\smallskip
\noindent\emph{Active at some $j$.}
Impose $T+x_{e,j}\equiv p^5\pmod{p^6}$. At $j$ the valuation is five.
At every other position $i$ of $e$ it is two, since
$x_{e,i}-x_{e,j}=(s_i-s_j)D_e$, $p^2\Vert D_e$ and $0<|s_i-s_j|<p$.

\smallskip
\noindent\emph{Ordinary or never active.}
Choose $d$ and impose
\[
  T+a_e\equiv d p^a\pmod{p^{a+1}},\qquad
  d\not\equiv-s_iD_e/p^a\pmod p\quad(i\in I).
\]
There are at most $r<p$ forbidden classes. The quotient
$(T+x_{e,i})/p^a$ is then a unit modulo $p$ for every $i$, so all
valuations on the word are $a$.

All moduli are pairwise coprime. In both cases $p^a\mid T+a_e$, so
$D_e\mid T+a_e$ for every word. Formula~\eqref{eq:isolate} excludes
every vertex outside the word at that prime.

Both cases fix the valuation of $T+x_v$ at every prime of every
$D_e$, even for vertices shared by several words. All further
conditions on $T$ will involve fresh primes.

\section{What survives division}\label{sec:local}
For each vertex $v$, let $A_v$ be the part of $T+x_v$ supported on primes
of $\prod_e D_e$, taking $T$ sufficiently large for positivity. The previous
congruences fix $A_v$ completely. Let $\E(v)=\{e:v(e,j)=v\}$ for $v$
in layer $j$. Each of these $m$ words contributes $J$ reserved primes
and $z_e$ ordinary primes to $A_v$.

\begin{lemma}\label{lem:local}
At each incidence $v=v(e,j)$ we have $D_e\mid A_v$ and
\begin{equation}\label{eq:local}
 \rho(A_v/D_e)=(2/3)^J\rho(A_v),\qquad
 \omega(A_v/D_e)=\omega(A_v)-J+h_{e,j}.
\end{equation}
\end{lemma}
\begin{proof}
Table~\ref{tab:local} gives the calculation at a prime of $D_e$.
The last column records the change in $\omega$ after division.
\begin{center}
\tabletitle{tab:local}{Effect of division by $D_e$ at position $j$}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcccc@{}}
\toprule
Prime at position $j$ & $\nu_p(A_v)$ & $\nu_p(A_v/D_e)$ &
Factor in $\rho$ & $\Delta\omega$\\
\midrule
Ordinary                & 1 & 0 & $1$   & $-1$\\
Reserved, inactive at $j$ & 2 & 0 & $2/3$ & $-1$\\
Reserved, active at $j$   & 5 & 3 & $2/3$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
For a reserved prime the two possibilities give the same factor,
since $\rho(1)/\rho(p^2)=\rho(p^3)/\rho(p^5)=2/3$.
Exactly $h_{e,j}+z_e$ of the $J+z_e$ primes survive. Thus the loss is
\[
       \omega(A_v)-\omega(A_v/D_e)=(J+z_e)-(h_{e,j}+z_e)=J-h_{e,j}.\qedhere
\]
\end{proof}

\newpage
\subsection*{What the active primes cancel}
For example, if $z_e=2$ and $h_{e,j}=1$, three reserved primes
survive at position $j$. The other $J-3$ reserved primes and both
ordinary primes disappear. The net loss is $J-1$, just as it would
be with one active prime and no ordinary primes.

Before division, the number of ordinary primes can still vary from
vertex to vertex. We compute its effect on both counts.

\lead{The counts before division}
Set
\[
 \ztot=\sum_{e\in\E(v)} z_e,\qquad
 H_v=\sum_{e\in\E(v)}(h_{e,j}+z_e),\qquad
 \Hmax=m(R-1+W).
\]
Here $\ztot\le mW$ and $H_v\le \Hmax$. Each reserved prime contributes
$3/2$ to $\rho(A_v)$, doubled if the prime is active at this vertex.
An ordinary prime contributes one. Consequently
\begin{equation}\label{eq:fixed}
       \rho(A_v)=(3/2)^{mJ}2^{H_v},\qquad
       \omega(A_v)=mJ+\ztot.
\end{equation}
Combining \eqref{eq:rho} and \eqref{eq:local} also recovers the identity
for the divisor count alone,
\[
        \frac{\tau(A_v/D_e)}{\tau(A_v)}=\frac{2^{h_{e,j}}}{3^J}.
\]
Thus $z_e$ has disappeared from the change under division. Its two
remaining contributions in \eqref{eq:fixed} are through $H_v$ and $\ztot$.

\section{The second sieve and the count of starts}\label{sec:finish}
Only now do we use the targets $u_j,t_j$ of Proposition~\ref{prop:core}.
The numbers $A_v$ are fixed. We can supply the missing powers of two
in $\rho$ using one prime at each vertex and adjust $\omega$ using primes
of exponent one.

\lead{How many fresh primes are needed}
At a vertex $v$ in layer $j$, set
\[
        f_v=\underbrace{1}_{\text{adjust }\rho}
           +\underbrace{(mW-\ztot)}_{\text{offset the deficit}}
           +\underbrace{t_j}_{\text{target shift}}\ \ge 1.
\]
The first prime has a variable exponent. Together with the $\ztot$
ordinary primes, the next $mW-\ztot$ fresh primes contribute $mW$ to
$\omega$. The last $t_j$ primes give the prescribed increase.

Choose $f_v$ fresh primes, distinct across all vertices, coprime to
$M\prod_eD_e$ and larger than every $|x_v-x_{v'}|$. At the current
vertex denote the first of these primes by $p_*$. Form $U_v$ by raising
$p_*$ to exponent $a$ and taking all the others to exponent one, where
\[
       a=2^{\Hmax-H_v+1}u_j-1,\qquad
       \rho(p_*^a)=\frac{a+1}{2}=2^{\Hmax-H_v}u_j .
\]
The inequality $H_v\le\Hmax$ gives $a\ge1$.
The other primes leave $\rho$ unchanged.

\newpage
\subsection*{The remaining linear forms}
Combining the two adjustments with \eqref{eq:fixed} gives
\begin{equation}\label{eq:completed}
 \rho(A_vU_v)=(3/2)^{mJ}2^{\Hmax}u_j,\qquad
 \omega(A_vU_v)=mJ+1+mW+t_j.
\end{equation}
The right sides now depend only on $r$ and the targets in layer $j$.
For each $p^\lambda\Vert U_v$ impose $T+x_v\equiv p^\lambda\pmod{p^{\lambda+1}}$.
The size of $p$ prevents it from dividing $T+x_{v'}$ for $v'\ne v$.

Combine all conditions on $T$ into $T=T_0+Q_2\xi$, taking $Q_2$ to be
the product of their coprime moduli. Choose $T_0$ so large that all
$T_0+x_v$ and $T_0+a_e$ are positive. For $v$ in layer $j$ put
\[
  \eta_j=\prod_{p\mid M}p^{\nu_p(b+s_j)},\qquad
  F_v(\xi)=\frac{T_0+Q_2\xi+x_v}{\eta_jA_vU_v}.
\]
Since $P\equiv1$ and $\beta_v\equiv0$ modulo $M$, we have
$T+x_v\equiv b+s_j\pmod M$. Thus the primes of $M$ contribute exactly
$\eta_j$. For every other prime of $Q_2$ we fixed the valuation using
a strictly higher prime power. Consequently
\[
 \nu_p(T+x_v)=\nu_p(\eta_jA_vU_v)<\nu_p(Q_2)\qquad(p\mid Q_2).
\]
In particular, for $p\mid Q_2$ the slope of $F_v$ is a multiple
of $p$ and its constant term is a unit modulo $p$. Thus $F_v$ is integral
and always coprime to $Q_2$. The forms have positive slopes and distinct roots $-(T_0+x_v)/Q_2$. If $p\nmid Q_2$
then $p>2E>k$, so the $k$ forms cannot exclude all classes modulo $p$.

\subsection*{Choosing a word after the second sieve}
Apply the result in Section~\ref{sec:cover} to these $k$ forms. For
$\gg\Xi/(\log\Xi)^k$ integers $1\le\xi\le\Xi$, all $F_v(\xi)$ are
squarefree and
\[
          c(v)=\omega(F_v(\xi))\in\{1,\ldots,R\}\qquad(v\in\V).
\]
For each such $\xi$, Lemma~\ref{lem:labels} gives a word $e$ with
$h_{e,j}+c(v(e,j))=R$ for every $j$. The word may change with $\xi$.
The labels were chosen to cover every map $c$, including maps produced by
forms that depend on the labels themselves.

\subsection*{Recovering the shifts}
For the selected word, $N=(T+a_e)/D_e$ is a positive integer by
Section~\ref{sec:first}. Since $D_e\equiv1$,
$a_e\equiv0$ and $T\equiv b$ modulo $M$, it belongs to the required
residue class. For $v=v(e,j)$ we have
\[
 N+s_j=\frac{T+x_v}{D_e}
       =\eta_j\frac{A_v}{D_e}U_vF_v(\xi),\qquad
 Z_j=(N+s_j)^{(M)}=\frac{A_v}{D_e}U_vF_v(\xi).
\]
The factors on the right are pairwise coprime. The squarefree factor
$F_v(\xi)$ contributes one to $\rho$ and $c(v)$ to $\omega$. Using
\eqref{eq:local}, \eqref{eq:completed} and \eqref{eq:cover}, we obtain
\begin{align*}
 \rho(Z_j)&=(2/3)^J(3/2)^{mJ}2^{\Hmax} u_j
           =(3/2)^{(m-1)J}2^{\Hmax} u_j,\\
 \omega(Z_j)&=mJ+1+mW+t_j-J+h_{e,j}+c(v)\\
             &=(m-1)J+1+mW+R+t_j.
\end{align*}

\newpage
The selected word no longer occurs in either count.
As $\tau(Z_j)=2^{\omega(Z_j)}\rho(Z_j)$, we obtain \eqref{eq:core} with
\begin{equation}\label{eq:star}
 \begin{aligned}
 K_*&=3^{J(m-1)}2^{\Hmax+1+mW+R},\\
 C_*&=J(m-1)+1+mW+R .
 \end{aligned}
\end{equation}

\subsection*{Counting distinct starting points}
Set $\Xi=X/(2Q_2)$. For all sufficiently large $X$ we have
$T_0+a_e\le X/2$ for every word. Since $Q_2\xi\le X/2$ and $D_e\ge1$,
every selected $N$ is at most $X$. For a fixed $e$ the map $\xi\mapsto(T_0+Q_2\xi+a_e)/D_e$ is
strictly increasing. Any one $N$ therefore arises from at most $E$
arguments $\xi$, even when different words produce it. Thus
\[
 \#\{N\le X:\ N\equiv b\pmod M,\ \eqref{eq:core}\text{ holds}\}
     \gg \frac{1}{E}\frac{\Xi}{(\log\Xi)^k}
     \gg \frac{X}{(\log X)^{k_r}} .
\]
Both $E$ and $Q_2$ are fixed as $X$ grows. Neither sieve needs an
estimate uniform in the coefficients of its forms. This proves
Proposition~\ref{prop:core} and hence, by
\hyperref[sub:restore]{restoring the removed factors},
Theorem~\ref{thm:consec}.\hfill$\square$

\subhead{Computing the constants for consecutive integers}{alg:constants}
Here \emph{explicit} means computable from $r$ alone by a finite procedure.
The constants are independent of $y,z_e,T_0$ and can be very large.

\begin{center}
\setlength{\fboxsep}{10pt}
\fcolorbox{sea!72}{sea!3}{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\setlength{\parskip}{4pt}
\noindent\textbf{\color{ink}Algorithm for $K_r,C_r,k_r$}\hfill
\textbf{Input}\enspace An integer $r\ge2$.
\par
\noindent Use $\displaystyle \RB(d)=\left\lfloor\log_2
 \left(\frac{3d^2+4d+4}{2}\right)\right\rfloor$ as in Section~\ref{sec:cover}.
\par
\noindent\textbf{1.}\enspace Test powers of two $m>2r$ in increasing order,
using $R=\RB(rm^{r-1})$ at each test. Stop at the first $m$ with
$m>rR^r\lceil\log R\rceil$ as in \eqref{eq:mchoice}.
\par
\noindent\textbf{2.}\enspace Set $k=rm^{r-1}$, $R=\RB(k)$, $E=m^r$ and $W=\RB(E)$.
\par
\noindent\textbf{3.}\enspace Compute $J=r(R+W)$ and $\Hmax=m(R-1+W)$.
\par
\noindent\textbf{4.}\enspace Compute the constants in \eqref{eq:star} for the parts coprime to $M$,
\[
 K_*=3^{J(m-1)}2^{\Hmax+1+mW+R},\qquad
 C_*=J(m-1)+1+mW+R .
\]
\textbf{5.}\enspace Set $\Gamma=\lcm_{1\le i\le r}\tau(i)$ and $\delta=r-1$.
\par
\noindent\textbf{6.}\enspace Restore the removed factors by \eqref{eq:restore} and return
\[
\begin{aligned}
 K_r&=\Gamma 2^\delta K_*=\Gamma\,3^{J(m-1)}2^{\Hmax+mW+R+r},\\
 C_r&=C_*+\delta=J(m-1)+mW+R+r,\\
 k_r&=k=rm^{r-1}.
\end{aligned}
\]
\end{minipage}}
\end{center}
The search terminates since $R=O_r(\log m)$. In $C_r$, the other $m-1$
words contribute $J(m-1)$ reserved primes. The ordinary primes and their
supplement contribute $mW$. The covering gives $R$, and the last $r$
come from the prime used to adjust $\rho$ and the offset $\delta=r-1$.
The $k$ forms of the second sieve determine the exponent $k_r$.

\newpage
\section{From shifts to linear forms}\label{sec:linear}
For the family $\LL$ of Theorem~\ref{thm:forms} define
\[
 \Lambda=\lcm_{j\in I}a_j,\qquad
 \djL=\frac{\Lambda}{a_j},\qquad \sigma_j=\djL b_j .
\]
Then $\djL L_j(n)=\Lambda n+\sigma_j$. The shifts $\sigma_j=\Lambda b_j/a_j$
are distinct because the roots are distinct. We will apply
Proposition~\ref{prop:core} with $N=\Lambda n$ and $s_j=\sigma_j$.
All prime divisors of $\djL$ divide $\Lambda$, so including these primes
in $M$ ensures $(L_j(n))^{(M)}=(N+\sigma_j)^{(M)}$.

\begin{proof}[Proof of Theorem~\ref{thm:forms}]
Let $S$ consist of the primes up to $Y_0$ and all primes dividing $\Lambda$.
For each prime $p$ let $\ell_p$ be the least positive integer with $p^{\ell_p}>r$.
For $p\in S$, choose a residue class modulo $p^{\ell_p}$ on which none of
the primitive forms $L_j/g_j$ vanishes modulo $p^{\ell_p}$.
If the slope is a unit, the form excludes one class. Otherwise its
constant term is a unit and it excludes none. There are at most $r$
excluded classes. Combine the chosen classes by the Chinese remainder
theorem and take a representative $n_0$ large enough for positivity.

Set $M=\Lambda\prod_{p\in S}p^{\ell_p}$ and $b=\Lambda n_0$.
Condition (i) of Proposition~\ref{prop:core} holds by definition of $S$.
Since $g_j\mid a_j$, we have $\djL g_j\mid\Lambda$. For each $p\mid M$,
\[
 \nu_p(b+\sigma_j)=\nu_p(\djL g_j)+\nu_p(L_j(n_0)/g_j)
            <\nu_p(\Lambda)+\ell_p=\nu_p(M).
\]
This proves (ii). Take $N$ as in Proposition~\ref{prop:core}, so $N+\sigma_j>0$ for all $j$.
Then $n=N/\Lambda$ is an integer with $n\equiv n_0\pmod{p^{\ell_p}}$ for each $p\in S$.
The valuations of $L_j(n)/g_j$ at these primes agree with those at $n_0$, giving
\[
 L_j(n)=\gamma_j Z_j,\qquad
 \gamma_j=\prod_{p\in S}p^{\nu_p(L_j(n_0))},\qquad
 Z_j=(N+\sigma_j)^{(M)}.
\]
For the adjustments in \eqref{eq:adjust} take $\delta=\DL$ and $\Gamma=\GL$, where
\begin{align*}
 \DL&=r-1+\max_j\omega(g_j),\\
 \GL&=\prod_p\lcm\{1+\nu_p(g_j)+i:j\in I,\ 0\le i<\ell_p\}.
\end{align*}
Only primes up to $r$ or dividing some $g_j$ contribute to $\GL$.
Each prime of $\gamma_j$ either divides $g_j$ or is at most $r$, giving
$\omega(\gamma_j)\le\DL$. Each local factor of $\tau(\gamma_j)$ divides
the corresponding least common multiple, so $\tau(\gamma_j)\mid\GL$.
By \eqref{eq:restore} the constants are
\[
        \KL=\GL 2^{\DL}K_*,\qquad \CL=C_*+\DL .
\]
They depend only on $r$ and the contents. Counting $N\le\Lambda X$ proves
the bound for $n\le X$ with the same exponent $k_r$.
\end{proof}

\lead{Ratios in an arithmetic progression}
The proof of Corollary~\ref{cor:ratios} now applies to these forms.
For any modulus $d\in\N$ and $a\in\Z$, the forms $L_j(ds+a)$ still have
distinct roots. Taking $n=ds+a$ gives both lists of ratios in the class
$a\bmod d$ with the same exponent $k_r$. The contents, and hence the
constants for the exact values, may change with the progression.

For example, restricting $n$ to $1\bmod 6$ gives the triple
$6s+1,6s+2,6s+3$. These forms have contents $1,2,3$ and distinct roots,
so we can still prescribe both pairs of successive ratios.

\newpage
\section{Examples and scope}\label{sec:end}
\lead{A single multiplier for every gap}
For every fixed positive gap $h$, Goldston et al.\ \cite{six} obtained
infinitely many pairs $n,n+h$ having the same fixed multiset of nonzero
prime exponents. Theorem~\ref{thm:forms} gives uniformity in $h$ for the
two counts. For $\LL=(n,n+h)$ both contents are one, so $\DL=1$ and
$\GL=2$ since only $p=2$ contributes. These are precisely the restoration
parameters for two consecutive integers. Thus the same constants $K_2,C_2$
work for every $h,u,v\in\N$. Infinitely many $n$ satisfy
\[
       \tau(n)=K_2u,\quad \tau(n+h)=K_2v,\qquad
       \omega(n)=\omega(n+h)=C_2 .
\]
The threshold for $X$ and the implied constant may depend on $h,u,v$.

\lead{Three consecutive integers}
Table~\ref{tab:three} evaluates the algorithm of Section~\ref{sec:finish}
at $r=3$.
\begin{center}
\tabletitle{tab:three}{Parameters for three consecutive integers}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & General choice & $r=3$\\
\midrule
Choices per digit & First power of two as in \eqref{eq:mchoice} & $2^{24}$\\
Words and vertices & $E=m^r$, $k_r=rm^{r-1}$ & $2^{72}$, $3\cdot2^{48}$\\
Prime count bounds & $R=\RB(k_r)$, $W=\RB(E)$ & $99$, $144$\\
Reserved primes per word & $J=r(R+W)$ & $729$\\
Bound on active primes & $\Hmax=m(R-1+W)$ & $4\,060\,086\,272$\\
Factors in \eqref{eq:restore} & $\Gamma=\lcm_{1\le i\le r}\tau(i)$, $\delta=r-1$ & $2$, $2$\\
\bottomrule
\end{tabular}
\end{center}
Testing the powers of two from $2^3$ to $2^{24}$ by the
\hyperref[alg:constants]{procedure in Section~\ref*{sec:finish}} gives
the first success at $2^{24}$. Indeed,
$3\cdot99^3\lceil\log99\rceil=14\,554\,485<2^{24}$.
The counting exponent is $k_3=844\,424\,930\,131\,968$.
Using $\Gamma=2$ and $\delta=2$ in \eqref{eq:restore} yields
\[
 K_3=2^{103+386\cdot2^{24}}3^{729(2^{24}-1)},\qquad
 C_3=729(2^{24}-1)+144\cdot2^{24}+102 .
\]
Thus the two equalities
\[
 \boxed{\begin{aligned}
  \tau(n)=\tau(n+1)=\tau(n+2)&=2^{6\,476\,005\,479}\,3^{12\,230\,589\,735},\\
  \omega(n)=\omega(n+1)=\omega(n+2)&=14\,646\,508\,941
 \end{aligned}}
\]
hold simultaneously for infinitely many $n$. Every positive multiple
of $K_3$ is also possible with the same $C_3$. For example, taking
$u_j=2^{16\,777\,214}$ and $t_j=0$ gives the common divisor count
$2^{6\,492\,782\,693}\,3^{12\,230\,589\,735}$.

\lead{Limits of the construction}
The constants are sufficient values. The argument gives no practical
bound for the first occurrence, and it does not yield infinitely many
triples with common count $4$. It does not establish a triple
for every common count $D>2$ with $D\equiv\pm2\pmod{12}$ as in
\cite[\S5, item~3]{dl}. Finally, the change from exponent five to three
in Lemma~\ref{lem:local} preserves a distinct prime but loses two prime
factors counted with multiplicity. The same calculation therefore
does not prescribe $\Omega$.

\newpage
\section*{Acknowledgements}
The author used OpenAI's ChatGPT and Codex to help develop the
mathematical arguments and prepare the text of this paper.

\markboth{References}{}
\phantomsection

\phantomsection\label{lastpage}
\end{document}